\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newif\ifGPportable
\IfFileExists{T1BaskervilleF-LF.fd}
  {\newcommand{\PaperHeadingFamily}{BaskervilleF-LF}}
  {\GPportabletrue\newcommand{\PaperHeadingFamily}{jkposn}}
\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{\PaperHeadingFamily}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{strong-even-cubic-line-graphs}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{strong-even-cubic-line-graphs}{Author block patch failed}{}}
\makeatother
\usepackage{array,enumitem,needspace,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}

\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}

\makeatletter
\newdimen\@gp@fnmarkwidth
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \kern\@gp@fnmarkwidth\@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\makeatother

\ifGPportable
\makeatletter
\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{strong-even-cubic-line-graphs}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{strong-even-cubic-line-graphs}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{strong-even-cubic-line-graphs}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{strong-even-cubic-line-graphs}{Margin overlay patch failed}{}}
\makeatother
\else
\makeatletter
\@ifundefined{@gp@fnmarkwidth}{\newdimen\@gp@fnmarkwidth}{}
\ifPDFTeX
\def\@makefnmark{%
  \hbox{%
    \setbox\z@=\hbox{\@textsuperscript{\normalfont\footnotesize\@thefnmark}}%
    \global\@gp@fnmarkwidth=\wd\z@%
    \setbox\tw@=\copy\z@%
    \immediate\pdfxform\tw@%
    \pdfannot width\wd\z@ height\ht\z@ depth\dp\z@{%
      /Subtype /Watermark /F 708 /Contents ()%
      /AP << /N \the\pdflastxform\space 0 R >>%
    }%
  }%
}
\fi
\ifPDFTeX
\newbox\@gp@marginbox
\newdimen\@gp@marginwidth
\newdimen\@gp@marginheight
\newdimen\@gp@marginfirstheight
\newdimen\@gp@marginpadding
\newdimen\@gp@marginskip
\newdimen\@gp@margindepth
\newcount\@gp@marginserial
\long\def\@gp@marginappearance#1{%
  \begingroup
  \global\let\@gp@marginuri\@empty
  \setbox\@gp@marginbox=\vtop{%
    \hsize=\marginparwidth
    \def\href##1##2{%
      \ifx\@gp@marginuri\@empty
        \xdef\@gp@marginuri{\detokenize{##1}}%
      \else
        \PackageError{gp-margin-selection}{More than one URI in a margin note}%
          {Use a separate note for each reference.}%
      \fi
      \textcolor{\@urlcolor}{##2}%
    }%
    #1\par
  }%
  \@gp@marginfirstheight=\ht\@gp@marginbox
  \setbox\@gp@marginbox=\vbox{\unvbox\@gp@marginbox}%
  \@gp@marginpadding=\baselineskip
  \advance\@gp@marginpadding-\prevdepth
  \advance\@gp@marginpadding-\@gp@marginfirstheight
  \ifdim\@gp@marginpadding<\lineskiplimit
    \@gp@marginpadding=\lineskip
  \fi
  \@gp@marginskip=\baselineskip
  \advance\@gp@marginskip-\prevdepth
  \advance\@gp@marginskip-\ht\@gp@marginbox
  \ifdim\@gp@marginskip<\lineskiplimit
    \@gp@marginskip=\lineskip
  \fi
  \advance\@gp@marginpadding-\@gp@marginskip
  \vskip\@gp@marginpadding
  \@gp@marginwidth=\wd\@gp@marginbox
  \@gp@marginheight=\ht\@gp@marginbox
  \@gp@margindepth=\dp\@gp@marginbox
  \immediate\pdfxform\@gp@marginbox
  \edef\@gp@marginform{\the\pdflastxform}%
  \global\advance\@gp@marginserial\@ne
  \hbox{%
    \pdfannot width\@gp@marginwidth height\@gp@marginheight depth\@gp@margindepth{%
      /Subtype /Watermark /F 708 /Contents ()%
      /NM (GPmargin-\the\@gp@marginserial)%
      /AP << /N \@gp@marginform\space 0 R >>%
    }%
    \ifx\@gp@marginuri\@empty\else
      \pdfannot width\@gp@marginwidth height\@gp@marginheight depth\@gp@margindepth{%
        /Subtype /Link /F 4 /Border [0 0 0]%
        /A << /S /URI /URI (\pdfescapestring{\@gp@marginuri}) >>%
      }%
    \fi
    \vrule width0pt height\@gp@marginheight depth\@gp@margindepth
    \kern\@gp@marginwidth
  }%
  \endgroup
}
\else
\long\def\@gp@marginappearance#1{#1}
\fi
\renewcommand\@footnotetext[2][0pt]{%
  \marginpar{%
    \hbox{}\vspace*{#1}%
    \def\baselinestretch{\setspace@singlespace}%
    \reset@font\footnotesize%
    \@tufte@margin@par%
    \vspace*{-1\baselineskip}%
    \@gp@marginappearance{%
      \noindent
      \protected@edef\@currentlabel{%
        \csname p@footnote\endcsname\@thefnmark%
      }%
      \color@begingroup
        \@makefntext{\ignorespaces#2}%
      \color@endgroup
    }%
  }%
}
\renewcommand\marginnote[2][0pt]{%
  \ifthenelse{\boolean{@tufte@loadnatbib}}{%
    \let\cite\@tufte@infootnote@cite%
  }{}%
  \gdef\@tufte@citations{}%
  \marginpar{%
    \hbox{}\vspace*{#1}%
    \@tufte@marginnote@font\@tufte@marginnote@justification%
    \@tufte@margin@par\vspace*{-1\baselineskip}%
    \@gp@marginappearance{\noindent #2}%
  }%
  \@tufte@print@citations%
  \ifthenelse{\boolean{@tufte@loadnatbib}}{%
    \let\cite\@tufte@normal@cite%
  }{}%
}
\makeatother
\fi

\newcommand{\F}{\mathbb{F}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}

\expandafter\def\csname paper@BGHM13\endcsname{%
  Gunnar Brinkmann, Jan Goedgebeur, Jonas H\"agglund and Klas Markstr\"om.
  \href{https://doi.org/10.1016/j.jctb.2013.05.001}{%
    \emph{Generation and properties of snarks}}.
  J.~Combin. Theory Ser.~B \textbf{103}(4) (2013), 468--488.}
\expandafter\def\csname paper@Edm65\endcsname{%
  Jack Edmonds.
  \href{https://doi.org/10.6028/JRES.069B.004}{%
    \emph{Minimum partition of a matroid into independent subsets}}.
  J.~Res. Nat. Bur. Standards Sect.~B \textbf{69B}(1--2) (1965), 67--72.}
\expandafter\def\csname paper@HKOV17\endcsname{%
  Tony Huynh, Andrew~D.~King, Sang-il Oum and Maryam Verdian-Rizi.
  \href{https://doi.org/10.1002/jgt.22018}{%
    \emph{Strongly even-cycle decomposable graphs}}.
  J.~Graph Theory \textbf{84}(2) (2017), 158--175.}
\expandafter\def\csname paper@LWCY21\endcsname{%
  Wenzhong Liu, Jiancheng Wang, Qing Cui and Yan Yang.
  \href{https://doi.org/10.1016/j.ejc.2021.103315}{%
    \emph{Strongly even cycle decomposable 4-regular line graphs}}.
  European J.~Combin. \textbf{94} (2021), 103315.}
\expandafter\def\csname paper@LWWY24\endcsname{%
  Wenzhong Liu, Dandan Wang, Liping Wang and Yan Yang.
  \href{https://doi.org/10.1016/j.disc.2024.113921}{%
    \emph{Strongly even cycle decomposable non-planar line graphs}}.
  Discrete Math. \textbf{347}(5) (2024), 113921.}
\expandafter\def\csname paper@LYC20\endcsname{%
  Wenzhong Liu, Huazheng You and Qing Cui.
  \href{https://doi.org/10.1016/j.disc.2020.111904}{%
    \emph{On even cycle decompositions of line graphs of cubic graphs}}.
  Discrete Math. \textbf{343}(7) (2020), 111904.}
\expandafter\def\csname paper@Mar12\endcsname{%
  Klas Markstr\"om.
  \href{https://doi.org/10.1016/j.disc.2011.12.007}{%
    \emph{Even cycle decompositions of 4-regular graphs and line graphs}}.
  Discrete Math. \textbf{312}(17) (2012), 2676--2681.}
\expandafter\def\csname paper@MM13\endcsname{%
  Edita M\'a\v{c}ajov\'a and J\'an Maz\'ak.
  \href{https://doi.org/10.1016/j.disc.2013.04.027}{%
    \emph{On even cycle decompositions of 4-regular line graphs}}.
  Discrete Math. \textbf{313}(17) (2013), 1697--1699.}
\expandafter\def\csname paper@OAI26\endcsname{%
  OpenAI.
  \href{https://cdn.openai.com/pdf/04d1d1e4-bc75-476a-97cf-49055cd98d31/cdc_proof.pdf}{%
    \emph{A proof of the cycle double cover conjecture}}.
  2026.}
\expandafter\def\csname paper@Oum26\endcsname{%
  Sang-il Oum.
  \href{https://arxiv.org/abs/2607.16356}{%
    \emph{A proof of the cycle double cover conjecture by OpenAI: An exposition}}.
  Preprint arXiv:2607.16356v3 (2026).}
\expandafter\def\csname paper@Sey81\endcsname{%
  Paul~D.~Seymour.
  \href{https://doi.org/10.1016/0095-8956(81)90034-4}{%
    \emph{Even circuits in planar graphs}}.
  J.~Combin. Theory Ser.~B \textbf{31}(3) (1981), 327--338.}
\expandafter\def\csname paper@Zha94\endcsname{%
  Cun-Quan Zhang.
  \href{https://doi.org/10.1002/jgt.3190180106}{%
    \emph{On even circuit decompositions of Eulerian graphs}}.
  J.~Graph Theory \textbf{18}(1) (1994), 51--57.}

\title[Graph Puzzles III.4-preview: Strong even-cycle decompositions]
{Graph Puzzles III.4-preview: Strong even-cycle decompositions of cubic line graphs}
\author{Nikolay Ulyanov + AI-Slop}
\date{16 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles III.4-preview: Strong even-cycle decompositions of cubic line graphs},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  pdfsubject={Strong even-cycle decompositions of cubic line graphs},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove that for every finite connected bridgeless loopless cubic
multigraph $G$, the line graph $L(G)$ is strongly even-cycle decomposable:
every subdivision of $L(G)$ with an even number of edges admits a
partition of its edge set into cycles of even length. This answers a
question of M\'a\v{c}ajov\'a and Maz\'ak in the affirmative and resolves
Markstr\"om's conjecture that the line graph of every $2$-connected cubic
graph admits an even-cycle decomposition. Working in the equivalent
signed-graph setting and enlarging the class to permit edges replaced by
series chains of odd $2$-cycles, we eliminate $2$-edge cuts and use the
cycle double cover theorem to reduce a minimum counterexample to a simple
$3$-edge-connected cubic graph in which every vertex triangle of $L(G)$
has odd parity. We then show that every simple $3$-edge-connected cubic
graph contains an induced cycle $C$ whose complement $G - V(C)$ is
connected and has a path as its bridge-block tree, yielding a reduction
to a smaller bridgeless subcubic graph. The same proof provides a
deterministic polynomial-time algorithm for constructing an even-cycle
decomposition.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

An \emph{even-cycle decomposition} of a graph is a partition of its edge
set into cycles of even length. A connected graph with such a
decomposition is Eulerian and has an even number of edges. The converse fails
even for $K_5$. Seymour~\bothcite[-0.8cm]{Sey81} proved that
every $2$-connected Eulerian planar graph with an even number of edges
admits an even-cycle decomposition, and Zhang~\bothcite{Zha94} extended
this result to $2$-connected Eulerian $K_5$-minor-free graphs.

Following Huynh, King, Oum and Verdian-Rizi~\bothcite{HKOV17}, a graph
$H$ is \emph{strongly even-cycle decomposable} if every subdivision of
$H$ with an even number of edges admits an even-cycle decomposition.
Equivalently, using signed graphs, $H$ is strongly even-cycle
decomposable if and only if for every edge-signing
$\sigma \colon E(H) \to \F_2$ of even total parity, $E(H)$ can be
partitioned into cycles on which $\sigma$ sums to $0$. Both Seymour's
theorem and Zhang's theorem apply to all subdivisions and therefore
establish strong even-cycle decomposability.

Markstr\"om~\bothcite{Mar12} initiated the study of even-cycle
decompositions of $4$-regular line graphs and conjectured (Conjecture~3.1)
that the line graph $L(G)$ of every simple $2$-connected cubic graph $G$
admits an even-cycle decomposition. M\'a\v{c}ajov\'a and
Maz\'ak~\bothcite{MM13} proved that Markstr\"om's conjecture follows
from the Petersen colouring conjecture, verified a signed generalisation
for connected bridgeless cubic graphs of order at most $10$, and asked
(Question~1) whether $(L(G),\sigma)$ admits an even-cycle decomposition
for every connected simple bridgeless cubic graph $G$ and every even-parity
signing $\sigma$ of $L(G)$. Equivalently, as restated by Liu, Wang, Cui
and Yang~\bothcite{LWCY21} and by Liu, Wang, Wang and
Yang~\bothcite{LWWY24} (Question~1.2 in both papers), they asked whether
$L(G)$ is strongly even-cycle decomposable for every simple $2$-connected
cubic graph $G$. Connectedness matters here. If $G$ has two or more
components, assigning sign $1$ to just one line-graph edge in each of
two components and sign $0$ elsewhere gives even total parity but odd
parity in each of those components.

For cubic graphs on at most $36$ vertices, Brinkmann, Goedgebeur,
H\"agglund and Markstr\"om~\bothcite{BGHM13} verified that every
cyclically $4$-edge-connected graph other than the Petersen graph has
a cycle double cover consisting of even cycles. Liu, You and Cui~\bothcite{LYC20} proved
Markstr\"om's conjecture for $2$-connected cubic graphs of oddness at
most $4$. For the strong
subdivision problem, Liu, Wang, Cui and Yang~\citep[Theorem~1.3]{LWCY21}
proved that $L(G)$ is strongly even-cycle decomposable whenever $G$
contains a cycle $C$ such that $G - V(C)$ is a linear forest (in
particular, whenever $G$ has a dominating cycle), and Liu, Wang, Wang and
Yang~\citep{LWWY24} settled the case of simple $3$-connected cubic graphs
embedded in the projective plane or the torus.

In this paper we answer the question of M\'a\v{c}ajov\'a and Maz\'ak in
the affirmative for connected graphs and extend the result to loopless
cubic multigraphs.

\begin{theorem}\label{thm:main}
For every finite connected bridgeless loopless cubic multigraph $G$, the
line graph $L(G)$ is strongly even-cycle decomposable.
\end{theorem}

The hypothesis that $G$ is bridgeless is necessary: a bridge of $G$
corresponds to a cut-vertex of $L(G)$, and assigning odd total parity to
each side produces an even-parity signing of $L(G)$ admitting no
even-cycle decomposition (M\'a\v{c}ajov\'a and Maz\'ak~\citep{MM13}
note that the smallest simple cubic example has $10$ vertices).

Because a cubic graph $G$ has an even number of vertices, its line graph
$L(G)$ has $3|V(G)|$ edges, which is even. Applying \cref{thm:main} to
the trivial subdivision of $L(G)$ immediately settles Markstr\"om's
conjecture.

\begin{corollary}\label{cor:markstrom}
For every finite connected bridgeless loopless cubic multigraph $G$, the
line graph $L(G)$ admits an even-cycle decomposition.
\end{corollary}

Our proof is completely constructive once a cycle double cover of a
$3$-edge-connected cubic multigraph is available. Combining our reduction
with the recent proof of the cycle double cover theorem by
OpenAI~\bothcite[-0.3cm]{OAI26}, as presented by Oum~\bothcite{Oum26}, gives a
polynomial-time algorithm as well.

\begin{theorem}\label{thm:algo}
Let $G$ be a finite connected bridgeless loopless cubic multigraph.
Given $G$ and an even-parity signing $\sigma \colon E(L(G)) \to \F_2$,
one can compute an even-cycle decomposition of $(L(G),\sigma)$ in
deterministic polynomial time in $|V(G)|$. Given instead $G$ and a
subdivision $H$ of $L(G)$ with an even number of edges, specified by
the path replacing each edge of $L(G)$, one can compute an even-cycle
decomposition of $H$ in deterministic polynomial time in $|E(H)|$.
\end{theorem}

The proof of \cref{thm:main} proceeds by strengthening the induction
hypothesis to a class of signed $4$-regular multigraphs obtained from
cubic multigraphs by replacing a chosen set of edges with series chains
of odd digons (\cref{sec:model}). Allowing degree-$2$ vertices whose
vertex triangles retain a private degree-$2$ vertex lets subcubic pieces
reduce cleanly to smaller cubic multigraphs (\cref{lem:subcubic}). In a
minimum counterexample, a maximal series class eliminates all $2$-edge
cuts (\cref{sec:twocuts}). When every edge is marked, a cycle double
cover of the cubic multigraph lifts to a cycle partition whose parities
can be adjusted along a spanning tree of the cover incidences
(\cref{lem:all-marked}); deleting an unmarked edge incident with an even
triangle or a marked edge then forces a minimum counterexample to be a
simple $3$-edge-connected cubic graph with no marked edges and all vertex
triangles odd (\cref{sec:propagate}). In \cref{sec:bridge-path} we prove
that every simple $3$-edge-connected cubic graph admits an induced cycle
$C$ whose complement $G - V(C)$ is connected and has a path as its
bridge-block tree. Finally, in \cref{sec:cap}, we remove an even cycle
traversing the triangles around $C$ and reattach the complementary cycle
to $G - V(C)$ at two or three attachment edges, obtaining a smaller
bridgeless subcubic instance and completing the contradiction. The
algorithmic version (\cref{thm:algo}) is proved in \cref{sec:algo}.

\section{Signed graphs and the marked line-graph model}\label{sec:model}

All graphs considered in this paper are finite and loopless; parallel
edges are permitted, while a \emph{simple} graph has no parallel edges.
A \emph{cycle} is a connected $2$-regular subgraph; in a multigraph, two
parallel edges joining distinct vertices form a cycle of length $2$,
called a \emph{digon}. For a vertex $v$ of a graph $G$, we write
$\delta_G(v)$ for the set of edges of $G$ incident with $v$, and
$d_G(v) = |\delta_G(v)|$ for its degree. A graph is \emph{subcubic} if
every vertex has degree at most $3$, and \emph{cubic} if every vertex has
degree $3$.

For a loopless graph $G$, its \emph{line graph} $L(G)$ has vertex set
$E(G)$, and for each vertex $v \in V(G)$ and each unordered pair of
distinct edges $e, f \in \delta_G(v)$ there is an edge between $e$ and
$f$ in $L(G)$. Equivalently, two vertices of $L(G)$ are joined by $m \in
\{0,1,2\}$ edges if their corresponding edges in $G$ share $m$ common
end-vertices (this agrees with \citep{LWCY21}). Thus $L(G)$ is loopless,
and when $G$ is cubic, $L(G)$ is the edge-disjoint union of triangles
$T_v$ ($v \in V(G)$) and is $4$-regular.

A \emph{signed graph} is a pair $(H,\sigma)$ consisting of a loopless
graph $H$ and an edge-signing $\sigma \colon E(H) \to \F_2$. Equivalently,
$\Sigma = \{a \in E(H) : \sigma(a) = 1\}$ is the signature of negative
edges in the sense of \citep{MM13,LWCY21}. For any subgraph $F \subseteq
H$ (or edge set $F \subseteq E(H)$), we write
\[
  \sigma(F) = \sum_{a \in E(F)} \sigma(a) \in \F_2
\]
for its \emph{total parity}, where $E(F)=F$ for an edge set $F$.
We call $F$ \emph{even} if $\sigma(F) = 0$
and \emph{odd} if $\sigma(F) = 1$. An \emph{even-cycle decomposition} of
$(H,\sigma)$ is a partition of $E(H)$ into even cycles. Given any
subdivision $H'$ of a loopless graph $H$, defining $\sigma_{H'}(a) \in
\F_2$ to be the length modulo $2$ of the path replacing $a \in E(H)$
gives $\sigma_{H'}(H) \equiv |E(H')| \pmod 2$, and cycles of $H'$ of even
length correspond bijectively to even cycles of $(H,\sigma_{H'})$.
Consequently, as noted by Huynh, King, Oum and Verdian-Rizi
\citep{HKOV17} (see also \citep[Observation~2.1]{LWCY21}), a loopless
graph $H$ is strongly even-cycle decomposable if and only if $(H,\sigma)$
admits an even-cycle decomposition for every signing $\sigma$ with
$\sigma(H) = 0$.

We now enlarge the class of signed line graphs to carry parity-flexible
chains of digons.

\begin{definition}\label{def:marked-model}
Let $S$ be a connected bridgeless loopless subcubic multigraph with
minimum degree $\delta(S) \ge 2$, and let $M \subseteq E(S)$ be a set of
\emph{marked} edges (edges in $E(S) \setminus M$ are \emph{unmarked}),
with an integer $k_e \ge 1$ assigned to each $e \in M$. A \emph{signed
marked line graph} $(H,\sigma)$ over $(S,M)$ is constructed as follows.
\begin{enumerate}
  \item For each vertex $v \in V(S)$, take a triangle $T_v$ on three
  distinct vertices: if $d_S(v) = 3$, its vertices are the three
  \emph{incidence vertices} $(v,e)$ for $e \in \delta_S(v)$; if
  $d_S(v) = 2$, its vertices are the two incidence vertices $(v,e)$ for
  $e \in \delta_S(v)$ together with one \emph{private vertex} $p_v$. All
  triangles are initially vertex-disjoint.
  \item For each unmarked edge $e = uv \in E(S) \setminus M$, identify
  $(u,e)$ and $(v,e)$ into a single vertex $x_e$.
  \item For each marked edge $e = uv \in M$, keep $(u,e)$ and $(v,e)$
  distinct and join them by a chain of $k_e$ digons in series: introduce
  $k_e - 1$ new internal vertices $w_1,\dots,w_{k_e - 1}$, set
  $w_0 = (u,e)$ and $w_{k_e} = (v,e)$, and join $w_{j-1}$ to $w_j$ by two
  parallel edges for every $1 \le j \le k_e$. Call this digon chain the
  \emph{mark} on $e$.
  \item Assign $\sigma \colon E(H) \to \F_2$ so that every digon in every
  mark is odd (its two parallel edges have signs $0$ and $1$).
\end{enumerate}
We write $z_v = \sigma(T_v) \in \F_2$ for the parity of the triangle
$T_v$.
\end{definition}

Because $S$ is loopless, the incidence vertices of each triangle $T_v$
correspond to distinct edges of $S$ and are never identified with one
another, so $H$ is loopless. Every vertex of $H$ has degree $4$, except
that each private vertex $p_v$ (for $d_S(v) = 2$) has degree $2$. When
$S$ is cubic and $M = \emptyset$, the graph $H$ is precisely $L(S)$. The
total parity of the mark on $e \in M$ is $k_e \bmod 2$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[
  vtx/.style={circle,draw=black,fill=black,inner sep=1.5pt},
  priv/.style={circle,draw=black,fill=white,inner sep=1.7pt,line width=0.7pt},
  edg/.style={line width=0.75pt},
  odd/.style={line width=0.8pt,dashed},
  lbl/.style={font=\footnotesize}
]
  % Left panel: marked edge e = uv with k_e = 2 odd digons
  \begin{scope}[shift={(0,0)}]
    \node[vtx] (u1) at (-0.95, 0.62) {};
    \node[vtx] (u2) at (-0.95,-0.62) {};
    \node[vtx] (u0) at ( 0.00, 0.00) {};
    \draw[edg] (u1)--(u2)--(u0)--(u1);
    \node[lbl] at (-0.62, 0.00) {$T_u$};
    \node[lbl] at ( 0.02, 0.44) {$(u,e)$};

    \node[vtx] (w1) at (1.35, 0.00) {};
    \node[vtx] (v0) at (2.70, 0.00) {};
    \draw[edg] (u0) to[bend left=28] node[lbl,above=1pt] {$0$} (w1);
    \draw[odd] (u0) to[bend right=28] node[lbl,below=1pt] {$1$} (w1);
    \draw[edg] (w1) to[bend left=28] node[lbl,above=1pt] {$0$} (v0);
    \draw[odd] (w1) to[bend right=28] node[lbl,below=1pt] {$1$} (v0);
    \node[lbl] at ( 2.68, 0.44) {$(v,e)$};

    \node[vtx] (v1) at (3.65, 0.62) {};
    \node[vtx] (v2) at (3.65,-0.62) {};
    \draw[edg] (v1)--(v2)--(v0)--(v1);
    \node[lbl] at (3.32, 0.00) {$T_v$};
    \node[lbl] at (1.35, -1.15) {(a) Marked edge $e = uv$ ($k_e = 2$)};
  \end{scope}

  % Right panel: degree-2 vertex triangle suppressing to a digon
  \begin{scope}[shift={(5.85,0)}]
    \node[vtx] (a) at (0.00, 0.00) {};
    \node[vtx] (b) at (1.50, 0.00) {};
    \node[priv] (p) at (0.75, 0.88) {};
    \draw[edg] (a)--(b) node[midway,below=1pt,lbl] {$c$};
    \draw[edg] (a)--(p) node[midway,above left=-1pt,lbl] {$a$};
    \draw[edg] (p)--(b) node[midway,above right=-1pt,lbl] {$b$};
    \node[lbl,above=2pt of p] {$p_v$};
    \node[lbl,below=3pt of a] {$(v,e_1)$};
    \node[lbl,below=3pt of b] {$(v,e_2)$};

    \draw[-{Stealth[length=4.5pt]},line width=0.7pt] (1.98,0.28) -- (2.66,0.28);

    \node[vtx] (a2) at (3.15, 0.00) {};
    \node[vtx] (b2) at (4.55, 0.00) {};
    \draw[edg] (a2) to[bend left=28] node[lbl,above=1pt] {$a+b$} (b2);
    \draw[edg] (a2) to[bend right=28] node[lbl,below=1pt] {$c$} (b2);
    \node[lbl] at (3.85, -0.78) {$D_v$ (parity $z_v$)};
    \node[lbl] at (2.28, -1.15) {(b) Suppressing private vertex $p_v$};
  \end{scope}
\end{tikzpicture}
\caption{Local structure of a signed marked line graph: (a)~a marked edge
$e = uv$ joins $(u,e)$ and $(v,e)$ by $k_e$ odd digons in series;
(b)~suppressing the private degree-$2$ vertex $p_v$ of a degree-$2$
vertex $v \in V(S)$ replaces $T_v$ by a digon $D_v$ of parity
$z_v = a + b + c$.}\label{fig:model}
\end{figure}

We first record the basic property of marked edges.

\begin{lemma}\label{lem:mark-traversal}
Let $(H,\sigma)$ be a signed marked line graph over $(S,M)$, and let
$e = uv \in M$ have mark $D$ of total parity $s = k_e \bmod 2$.
\begin{enumerate}
  \item In any even-cycle decomposition $\cC$ of $(H,\sigma)$, the edges
  of $D$ are partitioned between two distinct cycles $C_1, C_2 \in \cC$,
  whose intersections with $D$ are edge-disjoint $(u,e)$--$(v,e)$ paths
  $Q_1, Q_2$ satisfying $\sigma(Q_1) + \sigma(Q_2) = s$.
  \item Conversely, for every pair $(s_1, s_2) \in \F_2^2$ with
  $s_1 + s_2 = s$, the mark $D$ can be partitioned into two edge-disjoint
  $(u,e)$--$(v,e)$ paths $Q_1, Q_2$ with $\sigma(Q_1) = s_1$ and
  $\sigma(Q_2) = s_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write the digons of $D$ in order as $D_1,\dots,D_{k_e}$, where $D_j$ joins
$w_{j-1}$ to $w_j$. In an even-cycle decomposition $\cC$, the two edges
of $D_1$ have opposite signs and therefore cannot form a cycle of $\cC$
by themselves; hence they belong to two distinct cycles $C_1, C_2 \in
\cC$. At each internal vertex $w_j$ ($1 \le j \le k_e - 1$), the four
incident edges are the two edges of $D_j$ and the two edges of $D_{j+1}$.
Since $C_1$ and $C_2$ enter $w_j$ on distinct edges of $D_j$, they must
leave $w_j$ on distinct edges of $D_{j+1}$. Inducting along $j =
1,\dots,k_e$ shows that $C_1 \cap D$ and $C_2 \cap D$ are edge-disjoint
$(u,e)$--$(v,e)$ paths $Q_1, Q_2$ partitioning $E(D)$, so
$\sigma(Q_1) + \sigma(Q_2) = \sigma(D) = s$.

For~\textup{(ii)}, choose one edge of each digon $D_1,\dots,D_{k_e - 1}$
arbitrarily for $Q_1$ and the other for $Q_2$. Since the two edges of the
odd digon $D_{k_e}$ have opposite signs, one choice for $D_{k_e}$ gives
$\sigma(Q_1) = s_1$, and then $\sigma(Q_2) = s + s_1 = s_2$.
\end{proof}

Our main theorem will be deduced from the following extension to signed
marked line graphs.

\begin{theorem}\label{thm:decorated}
Every signed marked line graph $(H,\sigma)$ with $\sigma(H) = 0$ over a
connected bridgeless loopless cubic multigraph $K$ admits an even-cycle
decomposition.
\end{theorem}

Taking $M = \emptyset$ in \cref{thm:decorated} yields \cref{thm:main}.
Before beginning the induction on $|V(K)|$, we isolate the cyclic-digon
base case and show how degree-$2$ vertices of a subcubic graph reduce to
a smaller cubic graph.

\begin{lemma}\label{lem:digon-cycle}
Let $D$ be a loopless $4$-regular signed graph formed by a cyclic chain
of $r \ge 2$ digons $D_1,\dots,D_r$ joining vertices $w_0, w_1, \dots,
w_{r-1}$ in cyclic order (indices modulo $r$). If $\sigma(D) = 0$, then
$(D,\sigma)$ admits an even-cycle decomposition.
\end{lemma}

\begin{proof}
If every digon $D_j$ is even, then $\{D_1,\dots,D_r\}$ is itself an
even-cycle decomposition. Otherwise some digon $D_{j^*}$ is odd.
Partition $E(D)$ into two edge-disjoint spanning cycles $L_1, L_2$ of
length $r$ by taking one edge of each $D_j$ into $L_1$ and the other into
$L_2$: choose the edges of $D_j$ ($j \ne j^*$) arbitrarily, and then
choose the edge of the odd digon $D_{j^*}$ for $L_1$ so that
$\sigma(L_1) = 0$. Since $\sigma(L_1) + \sigma(L_2) = \sigma(D) = 0$, we
also have $\sigma(L_2) = 0$, so $\{L_1, L_2\}$ is an even-cycle
decomposition.
\end{proof}

\begin{lemma}\label{lem:subcubic}
Let $n \ge 2$ be an integer, and suppose that \cref{thm:decorated} holds
for every connected bridgeless loopless cubic multigraph with fewer than
$n$ vertices. Let $S$ be a connected bridgeless loopless subcubic
multigraph with $\delta(S) \ge 2$ having fewer than $n$ vertices of
degree $3$, and let $(H,\sigma)$ be a signed marked line graph over
$(S,M)$ with $\sigma(H) = 0$. Then $(H,\sigma)$ admits an even-cycle
decomposition.
\end{lemma}

\begin{proof}
For every degree-$2$ vertex $v \in V(S)$, suppress the private degree-$2$
vertex $p_v$ of $T_v$ in $H$, replacing the $2$-edge path through $p_v$
by a single edge whose sign equals the parity of that path; this turns
$T_v$ into a digon $D_v$ of parity $z_v$ joining the two incidence
vertices of $v$ (\cref{fig:model}(b)). Let $(H_0,\sigma_0)$ be the
resulting signed graph; it has $\sigma_0(H_0) = \sigma(H) = 0$.
Unsuppressing all private vertices $p_v$ maps any even-cycle
decomposition of $(H_0,\sigma_0)$ to an even-cycle decomposition of
$(H,\sigma)$ (turning any digon $D_v$ used as a $2$-cycle back into the
even triangle $T_v$ and any edge representing the detour back into the
$2$-edge path through $p_v$, preserving parity and avoiding repeated
vertices).

If $S$ has no vertex of degree $3$, then $S$ is a cycle of length at
least $2$, so $H_0$ is a cyclic chain of at least $2$ digons and
\cref{lem:digon-cycle} yields an even-cycle decomposition of
$(H_0,\sigma_0)$.

Assume now that $S$ has at least one vertex of degree $3$, and let $K$ be
the cubic multigraph obtained from $S$ by suppressing all degree-$2$
vertices: each maximal path $P$ in $S$ whose internal vertices have
degree $2$ becomes a single edge $e_P$ joining its cubic end-vertices $u$
and $v$. Suppressing degree-$2$ vertices preserves connectedness and
bridgelessness. Moreover $K$ is loopless: a loop at a vertex $u \in V(K)$
would leave only one remaining incidence at $u$, making that third edge a
bridge of $K$ and contradicting that $S$ is bridgeless. Thus $K$ is a
connected bridgeless loopless cubic multigraph with $|V(K)| < n$.

In $H_0$, each edge $e_P = uv$ of $K$ corresponds to a series chain
$\mathcal{D}_P$ of $r_P \ge 0$ digons between $(u,e_P)$ and $(v,e_P)$.
We construct a signed marked line graph $(H',\sigma')$ over $(K,M')$.
For each incidence pair $(w,e)$ of $K$, initialise $\eta(w,e)=0$.
These values belong to the incidences before any identifications, so
the two ends of an unmarked edge may carry different values.
\begin{itemize}
  \item If $r_P=0$, then $P$ consists of a single unmarked edge. Keep
  $e_P$ unmarked and retain the identification of its two incidences.
  \item If $r_P \ge 1$ and $\mathcal{D}_P$ contains at least one odd
  digon, place $e_P$ in $M'$ and replace $\mathcal{D}_P$ by a mark of the
  same total parity $s_P = \sigma_0(\mathcal{D}_P)$ (using $1$ odd digon
  if $s_P = 1$, or $2$ odd digons if $s_P = 0$).
  \item If $r_P \ge 1$ and every digon $D_j$ in $\mathcal{D}_P$ is even,
  then both edges of $D_j$ carry the same sign $c_j \in \F_2$. Hence
  $\sigma_0(\mathcal{D}_P) = 0$, and every $(u,e_P)$--$(v,e_P)$ path
  through $\mathcal{D}_P$ has the common parity $c_P = \sum_j c_j \in
  \F_2$. Choose one end $u$ of $e_P$ and set $\eta(u,e_P)=c_P$.
  Leave $e_P$ unmarked, delete the digon edges and the internal vertices
  of $\mathcal{D}_P$, and identify $(u,e_P)$ and $(v,e_P)$ into $x_{e_P}$.
\end{itemize}
Write $\sigma_{0,w}(e,f)$ for the original sign of the edge of $T_w$
joining the incidences of $e$ and $f$, and $\sigma'_w(e,f)$ for its new
sign. For distinct $e,f\in\delta_K(w)$ set
\[
  \sigma'_w(e,f)=\sigma_{0,w}(e,f)+\eta(w,e)+\eta(w,f).
\]
At each vertex $w \in V(K)$, each incidence vertex of $T_w$ appears in
two edges of $T_w$, so $\sigma'(T_w) = \sigma_0(T_w)$ and
$\sigma'(H') = \sigma_0(H_0) = 0$.

By hypothesis, $(H',\sigma')$ admits an even-cycle decomposition $\cC'$.
We lift $\cC'$ back to an even-cycle decomposition of $(H_0,\sigma_0)$
simultaneously across all compressed paths $P$:
\begin{itemize}
  \item For each $e_P \in M'$, \cref{lem:mark-traversal}(i) states that
  its replacement mark is traversed by two distinct cycles
  $C_1', C_2' \in \cC'$ along edge-disjoint paths $Q_1', Q_2'$ with
  $\sigma'(Q_1') + \sigma'(Q_2') = s_P$. Since $\mathcal{D}_P$ contains
  an odd digon and has total parity $s_P$, partitioning every other digon
  of $\mathcal{D}_P$ arbitrarily and choosing the odd digon last splits
  $\mathcal{D}_P$ into two edge-disjoint $(u,e_P)$--$(v,e_P)$ paths
  $Q_1, Q_2$ with $\sigma_0(Q_i) = \sigma'(Q_i')$ ($i=1,2$). Replace
  $Q_i'$ by $Q_i$ inside $C_i'$.
  \item For each nonempty chain $\mathcal{D}_P$ of even digons, examine the four
  edges incident with $x_{e_P}$ in $H'$: two lie in $T_u$ and two in
  $T_v$. Because each cycle visits $x_{e_P}$ at most once, the two
  transitions through $x_{e_P}$ belong to two distinct cycles
  $C_1', C_2' \in \cC'$. Either
  both transitions stay within their own triangles (one pairing the two
  edges of $T_u$, the other pairing the two edges of $T_v$), in which
  case we split $x_{e_P}$ back into $(u,e_P)$ and $(v,e_P)$ and add each
  even digon of $\mathcal{D}_P$ as a $2$-cycle; or both
  transitions cross between $T_u$ and $T_v$, in which case we split
  $x_{e_P}$ back into $(u,e_P)$ and $(v,e_P)$ and insert the two
  edge-disjoint $(u,e_P)$--$(v,e_P)$ paths through $\mathcal{D}_P$ (each
  of parity $c_P$), one into $C_1'$ and one into $C_2'$.
\end{itemize}
Each lifted subgraph $C$ is a cycle. Indeed, a cycle $C'\in\cC'$ uses at
most one of the two paths inserted in any one chain, and different
chains have disjoint interiors. At an incidence $(w,e)$ the shift
$\eta(w,e)$ occurs twice if $C'$ pairs the two incident edges of $T_w$
and once if it uses just one of them.
Thus the $\eta$-terms summed along $C'$ cancel modulo $2$ everywhere
except at the even-digon chains $P$ crossed by $C'$, where they
contribute precisely $c_P$, matching the parity of the path inserted
through $\mathcal{D}_P$. Hence $\sigma_0(C) = \sigma'(C') = 0$ for every
lifted cycle, yielding an even-cycle decomposition of $(H_0,\sigma_0)$.
\end{proof}

\section{Eliminating two-edge cuts}\label{sec:twocuts}

Suppose for a contradiction that \cref{thm:decorated} is false, and let
$(H,\sigma)$ over $(K,M)$ be a counterexample with $|V(K)|$ minimum. We
first prove that $K$ has no $2$-edge cut.

\begin{lemma}\label{lem:3ec}
The cubic multigraph $K$ in a minimum counterexample is
$3$-edge-connected.
\end{lemma}

\begin{proof}
Suppose to the contrary that $K$ has a $2$-edge cut, and fix an edge
$e_0$ belonging to some $2$-edge cut of $K$. Let $S_0 \subseteq E(K)$ be
the set of edges $e \in E(K)$ such that either $e = e_0$ or $\{e_0, e\}$
is a $2$-edge cut of $K$ (equivalently, the maximal \emph{series class}
of edges belonging to the exact same cycles of $K$ as $e_0$). Then
$m = |S_0| \ge 2$.

Since $K$ is connected and bridgeless, $K - e_0$ is connected, and an
edge $e \in E(K - e_0)$ is a bridge of $K - e_0$ if and only if
$\{e_0, e\}$ is a $2$-edge cut of $K$, i.e., $e \in S_0 \setminus
\{e_0\}$. Contract each component of $K-S_0$ to a single vertex in
$K-e_0$, retaining the bridges. The resulting graph is a tree.
Every leaf of this tree must contain an end-vertex of
$e_0$, because the incident bridge of any other leaf would remain a
bridge of $K$. Since $S_0 \setminus \{e_0\}$ is nonempty and separates
the two ends of $e_0$, this tree is a path on $m$ vertices whose two
leaves contain the ends of $e_0$.

Hence $K - S_0$ consists of $m \ge 2$ connected bridgeless components
$B_1,\dots,B_m$, arranged in cyclic order with the edges
$e_1,\dots,e_m$ of $S_0$ numbered so that $e_m=e_0$ and $e_i$ joins
$v_i\in V(B_i)$ to $u_{i+1}\in V(B_{i+1})$ (indices modulo $m$). No component $B_i$ is a
single vertex, because a lone vertex in a loopless graph has degree $0$
inside $B_i$ and only two incident edges in $S_0$, contradicting that $K$
is cubic. Thus $|V(B_i)| \ge 2$ for every $i$, and consequently
$|V(B_i)| \le |V(K)| - 2$. Moreover $u_i \ne v_i$: if $u_i = v_i = w$,
then $w$ would have only one incident edge inside the connected graph
$B_i$ of order at least $2$, making that edge a bridge of $B_i$ (and of
$K$). Therefore every vertex of $B_i$ has degree $3$ in $B_i$ except
$u_i$ and $v_i$, which have degree $2$ in $B_i$.

For each unmarked $e_i\in S_0$, split $x_{e_i}$ into its two incidence
vertices, keeping the edges of each triangle at its own incidence.
For each marked $e_i\in S_0$, set aside its mark, retaining both
incidence vertices. This gives pairwise vertex-disjoint graphs
$H_1,\dots,H_m$. The graph $H_i$ consists of the triangles $T_x$ for
$x\in V(B_i)$ and the marks on $E(B_i)\cap M$. Its boundary vertices
$a_i=(u_i,e_{i-1})$ and $b_i=(v_i,e_i)$ are distinct and have degree $2$.
Let $s_i = \sigma(H_i) \in \F_2$. Each $H_i$
admits a partition of $E(H_i)$ into two edge-disjoint $a_i$--$b_i$ paths
$P_{i,1}, P_{i,2}$ together with a collection $\cC_i^\circ$ of even
cycles: indeed, adding a single marked edge $f_i = u_i v_i$ to $B_i$ with
mark parity $s_i$ produces a connected bridgeless loopless cubic
multigraph $K_i$ with $|V(K_i)| = |V(B_i)| < |V(K)|$ and even total
parity $s_i + s_i = 0$; by minimality of $|V(K)|$, the signed marked line
graph of $K_i$ admits an even-cycle decomposition, and deleting the mark
on $f_i$ (using \cref{lem:mark-traversal}(i)) yields $P_{i,1}, P_{i,2}$
and $\cC_i^\circ$ with $\sigma(P_{i,1}) + \sigma(P_{i,2}) = s_i$.

In addition, whenever $s_i = 0$, the graph $H_i$ is itself a signed
marked line graph of even total parity over the connected bridgeless
loopless subcubic graph $B_i$, which has $|V(B_i)| - 2 < |V(K)|$ cubic
vertices and private vertices $a_i, b_i$ at $u_i, v_i$. By
\cref{lem:subcubic}, $H_i$ then admits an even-cycle decomposition
$\cD_i$.

We now consider two cases.

\emph{Case~1: $s_i = 0$ for all $i \in \{1,\dots,m\}$ and
$S_0 \cap M = \emptyset$.}
Take the even-cycle decomposition $\cD_i$ of each $H_i$ and reidentify
$b_i$ with $a_{i+1}$ for each unmarked edge $e_i \in S_0$. Because the
subgraphs $H_1,\dots,H_m$ are pairwise vertex-disjoint, every cycle of
$\cD_i$ lies entirely in $H_i$ and visits $b_i$ and $a_i$ at most once,
so reidentifying $b_i$ with $a_{i+1} \in V(H_{i+1})$ introduces no
repeated vertex on any cycle. Thus $\bigcup_{i=1}^m \cD_i$ is an even-cycle decomposition
of $(H,\sigma)$, a contradiction.

\emph{Case~2: Either $s_i = 1$ for some $i$, or $S_0 \cap M \ne \emptyset$.}
For each $i \in \{1,\dots,m\}$, take the decomposition
$(P_{i,1}, P_{i,2}, \cC_i^\circ)$ of $H_i$. For each marked edge
$e_j \in S_0 \cap M$ (of mark parity $t_j$), partition its mark into two
edge-disjoint $b_j$--$a_{j+1}$ paths $Q_{j,1}, Q_{j,2}$ with
$\sigma(Q_{j,1}) + \sigma(Q_{j,2}) = t_j$ (for unmarked $e_j$, identify
$b_j$ with $a_{j+1}$ and treat $Q_{j,1}, Q_{j,2}$ as empty paths).
Concatenating $P_{1,1}, Q_{1,1}, P_{2,1}, Q_{2,1}, \dots, P_{m,1},
Q_{m,1}$ forms a subgraph $L_1$, and concatenating $P_{1,2}, Q_{1,2},
\dots, P_{m,2}, Q_{m,2}$ forms an edge-disjoint complementary subgraph
$L_2$. Both $L_1$ and $L_2$ are cycles (with no repeated vertices)
because $m \ge 2$, the pieces were disjoint before gluing, $a_i\ne b_i$
in each piece, and the internal vertices of all marks on $S_0$ are
pairwise disjoint and disjoint from every $H_i$. Moreover,
\[
  \sigma(L_1) + \sigma(L_2)
  = \sum_{i=1}^m s_i + \sum_{e_j \in S_0 \cap M} t_j
  = \sigma(H) = 0,
\]
so $\sigma(L_1) = \sigma(L_2)$. If $\sigma(L_1) = 1$, we flip the parity
of both $L_1$ and $L_2$ simultaneously: if $s_i = 1$ for some $i$, then
$\sigma(P_{i,1}) \ne \sigma(P_{i,2})$ and exchanging $P_{i,1}$ with
$P_{i,2}$ flips both parities; otherwise some $e_j \in S_0 \cap M$ is
marked, and exchanging the two parallel edges of one odd digon inside the
mark on $e_j$ between $Q_{j,1}$ and $Q_{j,2}$ flips both parities while
keeping $L_1$ and $L_2$ cycles. Then $\{L_1, L_2\} \cup \bigcup_{i=1}^m
\cC_i^\circ$ is an even-cycle decomposition of $(H,\sigma)$, a
contradiction.
\end{proof}

\section{Mark propagation and odd vertex triangles}\label{sec:propagate}

Next we settle the case in which every edge of $K$ is marked by lifting a
cycle double cover, and use edge deletion to rule out all marks, even
triangles, and parallel edges in a minimum counterexample.

\begin{lemma}\label{lem:all-marked}
Let $K$ be a connected $3$-edge-connected loopless cubic multigraph, and
let $(H,\sigma)$ be a signed marked line graph over $(K, E(K))$ with
$\sigma(H) = 0$. Then $(H,\sigma)$ admits an even-cycle decomposition.
\end{lemma}

\begin{proof}
By the cycle double cover theorem (\citep{OAI26};
\citep[Theorem~1 and Proposition~15]{Oum26}), $K$ admits a list $\cF$ of
cycles such that every edge of $K$ belongs to exactly two entries of
$\cF$. Because $K$ is connected and cubic, no cycle $C$ can appear twice
in $\cF$: otherwise the third edge at any vertex of $C$ could not be
paired with either remaining incident edge to extend into a cycle of
$\cF$. Hence each edge $e \in E(K)$ belongs to two distinct cycles in
$\cF$.

At any vertex $v \in V(K)$ with incident edges $e_1, e_2, e_3$, let
$n_{ij}$ denote the number of cycles in $\cF$ using both $e_i$ and $e_j$.
Since each $e_i$ belongs to two cycles in $\cF$, we have
$n_{12} + n_{31} = n_{12} + n_{23} = n_{23} + n_{31} = 2$, which forces
$n_{12} = n_{23} = n_{31} = 1$. Thus each edge of $T_v$ is used exactly
once when we lift each cycle of $\cF$ into $H$: for every marked edge
$e \in E(K)$, partition its mark into two edge-disjoint paths
$Q_1(e), Q_2(e)$ between its two incidence vertices, assign $Q_1(e)$ to
one cycle of $\cF$ containing $e$ and $Q_2(e)$ to the other, and for each
$C \in \cF$ let $\widetilde{C}$ consist of the assigned mark paths for
$e \in E(C)$ together with the edge $(v,e)(v,f) \in E(T_v)$ at each
vertex $v \in V(C)$ where $C$ traverses $e$ and $f$. Because every
$C \in \cF$ is a cycle in $K$ and all marks have private internal
vertices, each $\widetilde{C}$ is a cycle in $H$, and
$\{\widetilde{C} : C \in \cF\}$ partitions $E(H)$.

Form an auxiliary multigraph $\Gamma$ with vertex set $\cF$ by adding,
for each $e \in E(K)$, an edge joining the two distinct cycles of $\cF$
containing $e$. At every vertex $v \in V(K)$, the three cycles passing
through $v$ form a triangle in $\Gamma$, and two adjacent vertices
$u, v \in V(K)$ share the two cycles traversing the edge $uv$. Since $K$
is connected and every cycle in $\cF$ visits at least one vertex of $K$,
$\Gamma$ is connected.

Choose a spanning tree $T_\Gamma$ of $\Gamma$ rooted at an arbitrary
cycle $C_0 \in \cF$. Process the non-root vertices of $T_\Gamma$ in
post-order from the leaves towards $C_0$: whenever the current cycle
$\widetilde{C}$ has $\sigma(\widetilde{C}) = 1$, let $e \in E(K)$ be the
edge of $K$ corresponding to the tree edge between $C$ and its parent
$C'$ in $T_\Gamma$, and swap the two parallel edges of one odd digon in
the mark on $e$ between $\widetilde{C}$ and $\widetilde{C}'$. This
exchanges two parallel edges with the same end-vertices, keeping both
$\widetilde{C}$ and $\widetilde{C}'$ cycles while flipping both
$\sigma(\widetilde{C})$ and $\sigma(\widetilde{C}')$. Once every non-root cycle is even, the root
cycle $\widetilde{C}_0$ satisfies
$\sigma(\widetilde{C}_0) = \sigma(H) = 0$ as well, giving an even-cycle
decomposition of $(H,\sigma)$.
\end{proof}

\begin{lemma}\label{lem:simple-odd}
In a minimum counterexample $(H,\sigma)$ over $(K,M)$, the graph $K$ is
simple, cubic, and $3$-edge-connected, $M = \emptyset$ (so $H = L(K)$),
and $z_v = 1$ for every $v \in V(K)$.
\end{lemma}

\begin{proof}
By \cref{lem:3ec}, $K$ is $3$-edge-connected. Suppose first that $K$ has
an unmarked edge $e = uv \in E(K) \setminus M$ such that either
$z_u = 0$ or $u$ is incident with some marked edge $f \in M$. Delete $e$
from $K$, leaving the subcubic multigraph $S = K - e$ and splitting the
vertex $x_e$ of $H$ into two private degree-$2$ vertices $p_u = (u,e)$ of
$T_u$ and $p_v = (v,e)$ of $T_v$. Because $K$ is $3$-edge-connected, $S$
is connected and bridgeless, with $\delta(S) \ge 2$ and $|V(K)| - 2$
cubic vertices. Its signed marked line graph $(H_S, \sigma)$ has the same
edge set and total parity $\sigma(H_S) = \sigma(H) = 0$, so by
\cref{lem:subcubic} it admits an even-cycle decomposition $\cC$.

Let $C \in \cC$ be the unique cycle visiting the degree-$2$ vertex $p_u$.
If $p_v \notin V(C)$, then reidentifying $p_u$ and $p_v$ into $x_e$
merges vertices belonging to two distinct cycles of $\cC$ and therefore
introduces no repeated vertex on any cycle, yielding an even-cycle
decomposition of $(H,\sigma)$.

Suppose instead that $p_u$ and $p_v$ lie on the same cycle $C \in \cC$.
Let $e_2, e_3$ be the two edges of $\delta_K(u) \setminus \{e\}$, so $T_u$
consists of the direct edge $d_u = (u,e_2)(u,e_3)$ and the $2$-edge
detour $q_u = (u,e_2) p_u (u,e_3)$. Since $p_u \in V(C)$, we have
$q_u \subset C$. Moreover $d_u \notin E(C)$: otherwise $C$ would equal
$T_u$ and could not contain $p_v \notin V(T_u)$. Hence $d_u$ belongs to a
second cycle $C' \in \cC \setminus \{C\}$, and since $p_v$ has degree $2$
in $H_S$ and already lies in $C$, we have $p_v \notin V(C')$.
\begin{itemize}
  \item If $z_u = 0$, then $\sigma(q_u) = \sigma(d_u)$. Exchanging $q_u$
  and $d_u$ between $C$ and $C'$ moves only the degree-$2$ vertex $p_u$
  from $C$ to $C'$, keeping both subgraphs even cycles (note that
  $C - q_u$ contains $p_v$ and therefore has length at least $2$, so
  $(C - q_u) + d_u$ is a cycle). Now $p_u$ and $p_v$ lie on distinct
  cycles and can be reidentified.
  \item If $z_u = 1$ and $u$ is incident with a marked edge $f = e_2 \in
  M$, examine the vertex $(u,f)$ of $H_S$. Its four incident edges are
  the edge $(u,f)p_u$ of $q_u$ (in $C$), the edge $d_u$ (in $C'$), and
  the two edges $a_1, b_1$ of the first odd digon $D_1$ of the mark on
  $f$. By \cref{lem:mark-traversal}(i), $a_1$ and $b_1$ lie on distinct
  cycles, so one (say $a_1$) lies in $C$ and the other ($b_1$) lies in
  $C'$. Simultaneously exchanging $q_u$ with $d_u$ and $a_1$ with $b_1$
  between $C$ and $C'$ changes each parity by $z_u + 1 = 0$
  and moves only the vertex $p_u$ from $C$ to $C'$ (as $a_1$ and $b_1$
  have the same end-vertices), keeping both subgraphs even cycles. Again
  $p_u$ and $p_v$ now lie on distinct cycles and can be reidentified.
\end{itemize}
In all cases we obtain an even-cycle decomposition of $(H,\sigma)$, a
contradiction.

Therefore no unmarked edge of $K$ is incident with an even triangle or a
marked edge. By \cref{lem:all-marked}, $M \ne E(K)$, so $K$ has at least
one unmarked edge. Since $K$ is connected, no edge can be marked:
$M = \emptyset$, and consequently $z_v = 1$ for every $v \in V(K)$.

Finally, suppose $K$ contains two parallel edges $e_1, e_2$ joining
vertices $u$ and $v$. If $|V(K)| > 2$, then the remaining two edges
incident with $\{u,v\}$ form a $2$-edge cut separating $\{u,v\}$ from
$V(K) \setminus \{u,v\}$, contradicting \cref{lem:3ec}. If $|V(K)| = 2$,
then $K$ is the triple-edge multigraph on $\{u,v\}$, so $H = L(K)$ is a
triangle with every edge doubled, which is a cyclic chain of $3$ digons
and admits an even-cycle decomposition by \cref{lem:digon-cycle}. Hence
$K$ is simple.
\end{proof}

\section{Induced cycles with path bridge-block trees}\label{sec:bridge-path}

Let $O$ be a connected graph. Deleting all bridges of $O$ partitions $O$
into connected bridgeless subgraphs (some of which may be single
vertices), called the \emph{bridge-blocks} of $O$. The \emph{bridge-block
tree} of $O$ is the tree whose vertices are the bridge-blocks of $O$ and
whose edges correspond to the bridges of $O$, joining the two
bridge-blocks incident with each bridge.

\begin{lemma}\label{lem:bridge-path}
Every finite simple $3$-edge-connected cubic graph $G$ contains an
induced cycle $C$ such that $O = G - V(C)$ is nonempty and connected, and
the bridge-block tree of $O$ is a path (possibly a single vertex).
\end{lemma}

\begin{proof}
Call a subgraph $B \subseteq G$ \emph{admissible} if $B$ is nonempty,
connected, and bridgeless (a single vertex is permitted) and $G - V(B)$
contains at least one cycle. An admissible subgraph exists: for any
vertex $x \in V(G)$, the graph $G - x$ is nonempty and has minimum degree
at least $2$ (since $G$ is simple and cubic), so $G - x$ contains a cycle
and $(\{x\}, \emptyset)$ is admissible. Choose an admissible subgraph $B$
of $G$ with $|V(B)|$ maximum.

We first show that $G - V(B)$ contains an induced cycle whose complement
in $G$ is connected. Among all cycles in $G - V(B)$, choose a cycle $C_0$
maximising the order of the component $R$ of $G - V(C_0)$ containing the
connected subgraph $B$. Because $G$ is $3$-edge-connected and $R$ has no
edges to $G - V(C_0) - V(R)$, there are at least $3$ edges between $R$
and $C_0$. Note that every vertex of $C_0$ already has degree $2$ in
$C_0$ and therefore has at most one incident edge outside $E(C_0)$.
\begin{itemize}
  \item If $C_0$ has a chord $xy$, neither $x$ nor $y$ can have a
  neighbour in $R$. Hence some neighbour $w \in V(C_0)$ of $R$ is an
  internal vertex of one of the two $x$--$y$ arcs $A_1, A_2$ of $C_0$,
  say $w \in V(A_1) \setminus \{x,y\}$. Replacing $A_1$ by $xy$ yields a
  cycle $C_0' = A_2 + xy$ in $G - V(B)$ whose complementary component
  containing $B$ contains $V(R) \cup \{w\}$, contradicting the choice of
  $C_0$. Thus $C_0$ is induced.
  \item If $G - V(C_0)$ has a second component $K \ne R$, then by
  $3$-edge-connectivity there are at least $3$ edges between $K$ and
  $C_0$, meeting at least $3$ distinct vertices of $C_0$. Choose a path
  $P$ with distinct end-vertices $x, y \in V(C_0)$ and all internal
  vertices in $V(K)$. Again neither $x$ nor $y$ is adjacent to $R$, so
  some neighbour $w \in V(C_0)$ of $R$ is an internal vertex of one
  $x$--$y$ arc $A_1$ of $C_0$. Replacing $A_1$ by $P$ produces a cycle
  $C_0' = A_2 \cup P$ in $G - V(B)$ whose complementary component
  containing $B$ contains $V(R) \cup \{w\}$, again contradicting the
  choice of $C_0$.
\end{itemize}
Therefore $G - V(B)$ contains an induced cycle with connected complement.

Now choose an induced cycle $C$ of $G - V(B)$ with connected complement
$O = G - V(C)$ such that $|V(C)|$ is \emph{minimum}. Notice that $O$ is
nonempty since $V(B) \subseteq V(O)$. Let $T$ be the bridge-block tree of
$O$. Because $B$ is connected and bridgeless, no bridge of $O$ can lie in
$E(B)$, so $B$ is contained in a single bridge-block $L_B \in V(T)$.

Suppose for a contradiction that $T$ is not a path. Then $T$ has at least
$3$ leaves. Every leaf bridge-block $L$ of $T$ is incident with only one
bridge of $O$, while $|\delta_G(V(L))| \ge 3$ by $3$-edge-connectivity of
$G$; hence $L$ sends at least $2$ edges to $C$. Since every vertex of $C$
receives at most one edge from $O$, the leaf bridge-blocks meet disjoint
sets of at least $2$ vertices on $C$, which forces $|V(C)| \ge 6$.

We claim that every leaf bridge-block $L \ne L_B$ of $T$ has
$|V(L)| \ge 2$. Suppose instead that $V(L) = \{x\}$ for some leaf
$L \ne L_B$. Then $x$ has one incident bridge in $O$ and two edges to
distinct vertices $u, v \in V(C)$ (as $G$ is simple). Let $A_1, A_2$ be
the two $u$--$v$ arcs of $C$ with $|E(A_1)| \le |E(A_2)|$, and form the
cycle $C' = A_1 + ux + xv$. Since $|V(C)| \ge 6$, we have
\[
  |V(C')| = |E(A_1)| + 2 \le \frac{|V(C)|}{2} + 2 < |V(C)|.
\]
Moreover $C'$ avoids $B$ (since $L \ne L_B$), and $C'$ is induced because
$C$ is induced and the only neighbours of $x$ on $C$ are $u$ and $v$.
Finally, $G - V(C')$ is connected: deleting the degree-$1$ vertex $x$
from $O$ leaves $O - x$ connected, and every internal vertex of $A_2$ has
its unique neighbour outside $C$ in $O - x$ (since $C$ is induced and
$x$ is adjacent only to $u$ and $v$ on $C$). This contradicts the
minimality of $|V(C)|$, proving that every leaf bridge-block $L \ne L_B$
has $|V(L)| \ge 2$ and therefore (being bridgeless) contains a cycle.

For each leaf $\ell$ of $T$, let $S(\ell) \subseteq V(T)$ be the
\emph{pendant path} of $\ell$, consisting of the vertices on the path
from $\ell$ up to, and excluding, the first vertex $b(\ell)$ of degree at
least $3$ in $T$. Because $T$ is not a path, these pendant paths are
pairwise disjoint. Since $T$ has at least $3$ leaves, we may choose a
leaf $\ell^*$ whose pendant path $S(\ell^*)$ does not contain $L_B$
(\cref{fig:reduction}(a)).

Let $T' = T - S(\ell^*)$. In $T'$, the vertex $b(\ell^*)$ retains degree
at least $2$ and every other vertex retains its degree from $T$, so every
leaf of $T'$ is an original leaf of $T$ and $T'$ has at least $2$ leaves.
In particular, every edge of $T'$ separates two subtrees each containing
an original leaf of $T$. Let $B'$ be the subgraph of $G$ induced by
$V(C) \cup \bigcup_{U \in V(T')} V(U)$. Clearly $B'$ is connected (as $C$
and $O' = G[\bigcup_{U \in V(T')} V(U)]$ are connected and linked by at
least $4$ edges from the leaves of $T'$). Furthermore, $B'$ is
bridgeless:
\begin{itemize}
  \item every edge of $C$ lies in the cycle $C$;
  \item every edge inside a bridge-block $U \in V(T')$ lies in a cycle
  inside $U$;
  \item every bridge of $O$ corresponding to an edge of $T'$ separates
  two components of $O'$ that each send at least $2$ edges to $C$, and so
  lies on a cycle passing through $C$;
  \item every edge between $C$ and $O'$ lies on a cycle in $B'$ because
  there are at least $4$ edges between the connected subgraphs $C$ and
  $O'$.
\end{itemize}
Since $V(B) \subseteq V(L_B) \subseteq V(O')$ and $V(C)$ is disjoint from
$V(B)$, we have $|V(B')| > |V(B)|$. Because $\ell^* \in S(\ell^*)$ is
disjoint from $B'$ and contains a cycle, $B'$ is admissible,
contradicting the maximality of $|V(B)|$. Therefore $T$ is a path.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[
  vtx/.style={circle,draw=black,fill=black,inner sep=1.5pt},
  blk/.style={circle,draw=black,fill=white,inner sep=2.2pt,line width=0.75pt},
  edg/.style={line width=0.75pt},
  dedg/.style={line width=0.75pt,dashed},
  lbl/.style={font=\footnotesize}
]
  % Left panel: pendant path pruning in bridge-block tree T
  \begin{scope}[shift={(0,0)}]
    \draw[edg] (0,0) ellipse (2.05cm and 0.42cm);
    \node[lbl] at (-2.25, 0) {$C$};

    % Tree T below C
    \node[blk] (l1) at (-1.45, -1.55) {};
    \node[blk,fill=black!15] (lb) at (-0.65, -1.55) {};
    \node[blk] (b)  at ( 0.15, -1.55) {};
    \node[blk] (l2) at ( 0.95, -2.05) {};
    \node[blk] (s1) at ( 0.95, -1.05) {};
    \node[blk,dashed] (ls) at ( 1.80, -1.05) {};

    \draw[edg] (l1)--(lb)--(b)--(l2);
    \draw[dedg] (b)--(s1)--(ls);

    % Attachment edges to C
    \draw[edg] (l1) -- (-1.65, -0.25);
    \draw[edg] (l1) -- (-1.20, -0.35);
    \draw[edg] (l2) -- ( 0.55, -0.40);
    \draw[edg] (l2) -- ( 1.05, -0.36);
    \draw[dedg] (ls) -- ( 1.50, -0.29);
    \draw[dedg] (ls) -- ( 1.85, -0.18);

    \node[lbl,below=2pt of lb] {$L_B$};
    \node[lbl,below=2pt of b] {$b(\ell^*)$};
    \node[lbl,below=2pt of ls] {$\ell^*$};
    \draw[rounded corners=4pt,densely dotted,line width=0.7pt]
      (0.68,-1.35) rectangle (2.06,-0.75);
    \node[lbl,right=2pt] at (2.08,-1.05) {$S(\ell^*)$};
    \node[lbl] at (0.05,-2.65) {(a) Deleting pendant path $S(\ell^*)$};
  \end{scope}

  % Right panel: active attachments on C and reduction of L_2
  \begin{scope}[shift={(6.7,0)}]
    % Cycle C on top with 3 active attachments
    \draw[edg] (0,0) ellipse (1.85cm and 0.40cm);
    \node[lbl] at (-2.12, 0) {$C$};

    \node[vtx] (va) at (-1.20, -0.30) {};
    \node[vtx] (vc) at ( 0.00, -0.40) {};
    \node[vtx] (vb) at ( 1.20, -0.30) {};
    \node[lbl,above=1pt of va] {$v_a$};
    \node[lbl,above=1pt of vc] {$v_c$};
    \node[lbl,above=1pt of vb] {$v_b$};

    % Path of bridge-blocks in O
    \draw[rounded corners=8pt,fill=black!5,edg]
      (-1.75,-1.85) rectangle (-0.75,-1.15);
    \draw[rounded corners=8pt,fill=black!5,edg]
      (-0.40,-1.85) rectangle ( 0.40,-1.15);
    \draw[rounded corners=8pt,fill=black!5,edg]
      ( 0.75,-1.85) rectangle ( 1.75,-1.15);
    \draw[edg] (-0.75,-1.50)--(-0.40,-1.50);
    \draw[edg] ( 0.40,-1.50)--( 0.75,-1.50);

    \node[vtx] (ua) at (-1.20,-1.25) {};
    \node[vtx] (uc) at ( 0.00,-1.25) {};
    \node[vtx] (ub) at ( 1.20,-1.25) {};
    \node[lbl] at (-1.25,-1.60) {$U_1$};
    \node[lbl] at ( 1.25,-1.60) {$U_2$};

    \draw[edg,line width=1.1pt] (va)--(ua) node[midway,left=1pt,lbl] {$e_a$};
    \draw[edg,line width=1.1pt] (vc)--(uc) node[midway,right=1pt,lbl] {$e_c$};
    \draw[edg,line width=1.1pt] (vb)--(ub) node[midway,right=1pt,lbl] {$e_b$};

    % Inactive attachment dashed
    \node[vtx] (vi) at (-0.68,-0.36) {};
    \draw[dedg] (vi)--(-0.96,-1.15);
    \node[vtx] (vj) at ( 0.68,-0.36) {};
    \draw[dedg] (vj)--( 0.96,-1.15);

    \node[lbl] at (0.00,-2.65) {(b) Active attachments to $U_1$, $U_2$ (and $u_c$)};
  \end{scope}
\end{tikzpicture}
\caption{Structural reduction in \cref{sec:bridge-path,sec:cap}:
(a)~pruning a pendant path $S(\ell^*)$ disjoint from $L_B$ enlarges the
admissible subgraph $B$; (b)~once the bridge-block tree of $O = G - V(C)$
is a path with end-blocks $U_1, U_2$, selecting two or three active
attachment edges bridges all bridges of $O$ and leaves every vertex of
$O$ with at most one inactive attachment.}\label{fig:reduction}
\end{figure}

\section{Completing the proof via active attachments}\label{sec:cap}

We now complete the proof of \cref{thm:decorated}, and hence of
\cref{thm:main} and \cref{cor:markstrom}.

\begin{proof}[Proof of \cref{thm:decorated}]
Let $(H,\sigma)$ over $(K,M)$ be a counterexample with $|V(K)|$ minimum.
By \cref{lem:simple-odd}, $G = K$ is simple, cubic, and
$3$-edge-connected, $M = \emptyset$ (so $H = L(G)$), and $z_v = 1$ for
every $v \in V(G)$.

Apply \cref{lem:bridge-path} to obtain an induced cycle $C = v_0 v_1 \dots
v_{k-1} v_0$ ($k \ge 3$) in $G$ such that $O = G - V(C)$ is nonempty and
connected and its bridge-block tree $T$ is a path. Write
$c_i = v_i v_{i+1}$ (indices modulo $k$) for the edges of $C$. Because
$C$ is induced and $G$ is cubic, each vertex $v_i \in V(C)$ has a unique
incident edge $e_i = v_i u_i$ with $u_i \in V(O)$; call these $k$ edges
the \emph{attachment edges} between $C$ and $O$. Note that $|V(O)| = 1$
can occur only when $k = 3$ and $G \cong K_4$, since $u_0$ has degree $3$
and $C$ is induced.

In $L(G)$, each triangle $T_{v_i}$ ($v_i \in V(C)$) has vertices
$x_{c_{i-1}}, x_{c_i}, x_{e_i}$, so between $x_{c_{i-1}}$ and $x_{c_i}$
it provides the direct edge $d_i = x_{c_{i-1}} x_{c_i}$ and the $2$-edge
detour $q_i = x_{c_{i-1}} x_{e_i} x_{c_i}$, which satisfy
$\sigma(q_i) = \sigma(d_i) + z_{v_i} = \sigma(d_i) + 1$. For any subset
$A \subseteq V(C)$, let $L_1(A)$ be the subgraph formed by taking the
direct edge $d_i$ at every $v_i \in A$ and the detour $q_i$ at every
$v_i \in V(C) \setminus A$, and let $L_2(A)$ be the complementary
subgraph taking $q_i$ at every $v_i \in A$ and $d_i$ at every
$v_i \in V(C) \setminus A$. Since the vertices $x_{c_0},\dots,x_{c_{k-1}}$
and $x_{e_0},\dots,x_{e_{k-1}}$ of $L(G)$ are pairwise distinct and
$k \ge 3$, both $L_1(A)$ and $L_2(A)$ are cycles of $L(G)$
partitioning $\bigcup_{i=0}^{k-1} E(T_{v_i})$.

Choose two distinct vertices $v_a, v_b \in V(C)$ as follows:
\begin{itemize}
  \item If $O$ has at least one bridge, then $T$ is a path with two
  distinct end bridge-blocks $U_1, U_2$; each $U_j$ sends at least $2$
  attachment edges to $C$ (as in the proof of \cref{lem:bridge-path}). Choose
  $v_a, v_b \in V(C)$ with $u_a \in V(U_1)$ and $u_b \in V(U_2)$
  (\cref{fig:reduction}(b)). Then $u_a \ne u_b$ because $U_1$ and $U_2$
  are disjoint.
  \item If $O$ is bridgeless, choose any two distinct vertices
  $v_a, v_b \in V(C)$. Whenever $|V(O)| \ge 2$, every vertex of the
  connected bridgeless graph $O$ has degree at least $2$ in $O$ and hence
  is incident with at most one attachment edge, so again $u_a \ne u_b$.
\end{itemize}
Set $A_0 = \{v_a, v_b\}$. If $\sigma(L_1(A_0)) = 0$, set $A = A_0$.
Otherwise, since $k \ge 3$, choose a third vertex $v_c \in V(C) \setminus
A_0$ and set $A = \{v_a, v_b, v_c\}$; replacing the detour $q_c$ by the
direct edge $d_c$ flips the parity by $z_{v_c} = 1$, so
$\sigma(L_1(A)) = 0$. Write $L_1 = L_1(A)$ and $L_2 = L_2(A)$, and call
the attachment edges $e_i$ with $v_i \in A$ \emph{active} and the
remaining attachment edges \emph{inactive}.

Delete $E(L_1)$ from $L(G)$, leaving the signed graph
$H^* = L(G) - E(L_1)$ of even total parity
$\sigma(H^*) = \sigma(L(G)) + \sigma(L_1) = 0$. In $H^*$, the cycle $L_2$
meets the subgraph $H_O = \bigcup_{u \in V(O)} T_u$ precisely at the two
or three active vertices $\{x_{e_i} : v_i \in A\}$, while every other
vertex of $L_2$ (namely $x_{c_0},\dots,x_{c_{k-1}}$) has degree $2$ in
$H^*$. Moreover, every inactive vertex $x_{e_i}$ ($v_i \notin A$) has
degree $2$ in $H^*$ and acts as a private vertex of $T_{u_i}$.

We verify that every vertex $u \in V(O)$ is incident with at most one
inactive attachment edge. When $|V(O)| = 1$, there are $3$ attachment
edges and $|A| \ge 2$, leaving at most $1$ inactive attachment edge. When
$|V(O)| \ge 2$, every vertex of $O$ has degree at least $1$ in $O$, and a
vertex $u \in V(O)$ has degree $1$ in $O$ (and hence $2$ attachment edges
to $C$) only if $\{u\}$ is a singleton end-block $U_1$ or $U_2$ of $T$;
for any such vertex, one of its two attachment edges is already active
($e_a$ or $e_b$), leaving at most one inactive attachment edge. Every
vertex $u \in V(O)$ with $d_O(u) \ge 2$ has at most one attachment edge
in total.

Suppress all degree-$2$ vertices $x_{c_0},\dots,x_{c_{k-1}}$ of $L_2$ in
$H^*$, giving each resulting edge the parity of the arc it replaces.
We consider the singleton case $|V(O)| = 1$ first, and then
$|V(O)| \ge 2$.

\emph{Case~1: $|V(O)| = 1$ (so $G \cong K_4$).}
Let $V(O) = \{u\}$ and let $v_c$ be the third vertex of $C$ besides
$v_a,v_b$. If $|A| = 2$, suppressing $x_{c_0}, x_{c_1}, x_{c_2}$
compresses $L_2$ into a digon $D_L$ between $x_{e_a}$ and $x_{e_b}$,
while suppressing the single inactive vertex $x_{e_c}$ compresses $T_u$
into an odd digon $D_u$ between $x_{e_a}$ and $x_{e_b}$; the resulting
graph is a cyclic chain of $2$ digons with total parity $0$. If
$|A| = 3$, suppressing $x_{c_0}, x_{c_1}, x_{c_2}$ compresses $L_2$ into
a triangle $T_w$ on $\{x_{e_a}, x_{e_b}, x_{e_c}\}$, which together with
$T_u$ forms a cyclic chain of $3$ digons with total parity $0$. In both
subcases \cref{lem:digon-cycle} yields an even-cycle decomposition;
unsuppressing the degree-$2$ vertices and restoring $L_1$ produces an
even-cycle decomposition of $(L(G),\sigma)$, a contradiction.

\emph{Case~2: $|V(O)| \ge 2$ and $|A| = 2$.}
Here $u_a \ne u_b$, and suppressing $x_{c_0},\dots,x_{c_{k-1}}$
compresses $L_2$ into a digon $D_L$ joining $x_{e_a} \in V(T_{u_a})$ and
$x_{e_b} \in V(T_{u_b})$. Let $S$ be the subcubic multigraph obtained
from $O$ by adding one new edge $f = u_a u_b$ (which may be parallel to
an existing edge of $O$). Because $u_a \ne u_b$, $S$ is loopless. Every
vertex $u \in V(O)$ has degree $d_S(u) = 3 - m(u) \in \{2,3\}$, where
$m(u) \in \{0,1\}$ is the number of inactive attachment edges at $u$.
Any $u_a$--$u_b$ path in $O$ contains every bridge of $O$, since each
such bridge separates $U_1$ from $U_2$. Adding $f$ closes this path
into a cycle, so $S$ is connected and bridgeless. The number of cubic
vertices of $S$ is at most $|V(O)| = |V(G)| - k \le |V(G)| - 3 < |V(G)|$.
\begin{itemize}
  \item If $D_L$ is an odd digon, then the compressed graph is a signed
  marked line graph over $(S, \{f\})$ (with $D_L$ as the single-digon
  mark on $f$) of total parity $0$. By \cref{lem:subcubic}, it admits an
  even-cycle decomposition. Unsuppressing $x_{c_0},\dots,x_{c_{k-1}}$
  along the two edges of $D_L$ (which lie on distinct cycles by
  \cref{lem:mark-traversal}(i)) and restoring $L_1$ gives an even-cycle
  decomposition of $(L(G),\sigma)$.
  \item If $D_L$ is an even digon, both edges of $D_L$ carry the same
  sign $c \in \F_2$. Delete $D_L$, identify $x_{e_a}$ with $x_{e_b}$ into
  a vertex $x_f$ (leaving $f$ unmarked in $S$), and add $c$ to the signs
  of both edges of $T_{u_a}$ incident with $x_{e_a}$. This leaves total
  parity equal to $0$, so \cref{lem:subcubic} yields an even-cycle
  decomposition $\cC_S$ of the resulting signed marked line graph over
  $(S,\emptyset)$. Examining the two transitions through $x_f$ in
  $\cC_S$ as in \cref{lem:subcubic}, either both stay within their own
  triangles (so we split $x_f$ back into $x_{e_a}, x_{e_b}$ and include
  the even cycle $L_2$ itself) or both cross between $T_{u_a}$ and
  $T_{u_b}$ on two distinct cycles of $\cC_S$ (so we split $x_f$ and
  insert the two internally disjoint $x_{e_a}$--$x_{e_b}$ arcs of $L_2$,
  each of parity $c$, one into each crossing cycle). Restoring $L_1$
  gives an even-cycle decomposition of $(L(G),\sigma)$.
\end{itemize}

\emph{Case~3: $|V(O)| \ge 2$ and $|A| = 3$.}
Suppressing $x_{c_0},\dots,x_{c_{k-1}}$ compresses $L_2$ into a signed
triangle $T_w$ on $\{x_{e_a}, x_{e_b}, x_{e_c}\}$. Let $S$ be obtained
from $O$ by adding one new cubic vertex $w$ joined to $u_a, u_b, u_c$ by
three unmarked edges $f_a = w u_a$, $f_b = w u_b$, $f_c = w u_c$ (note
that if $u_c \in \{u_a, u_b\}$, say $u_c = u_a$, then $f_a$ and $f_c$ are
parallel edges between $w$ and $u_a$, and since $e_a, e_c$ were distinct
attachment edges at $u_a$, we still have $d_S(u_a) \le d_G(u_a) = 3$).
Again $S$ is loopless, every vertex $u \in V(O)$ has
$d_S(u) = 3 - m(u) \in \{2,3\}$, and $d_S(w) = 3$. Moreover, $S$ is
connected and bridgeless: every bridge of $O$ separates $u_a$ from $u_b$
and lies on a cycle through the $2$-edge path $u_a w u_b$; $f_a$ and
$f_b$ lie on that same cycle (as $u_a \ne u_b$); and $f_c$ lies on a
cycle via $u_c$ and whichever of $u_a, u_b$ differs from $u_c$ (or forms
a digon if $u_c \in \{u_a, u_b\}$). The number of cubic vertices of $S$
is at most
\[
  |V(O)| + 1 = |V(G)| - k + 1 \le |V(G)| - 2 < |V(G)|.
\]
The compressed graph is precisely a signed marked line graph over
$(S, \emptyset)$ with triangle $T_w$ at $w$ and total parity $0$. By
\cref{lem:subcubic}, it admits an even-cycle decomposition. Unsuppressing
$x_{c_0},\dots,x_{c_{k-1}}$ replaces each edge of $T_w$ by its
corresponding arc of $L_2$ (whose internal vertices are pairwise disjoint
and disjoint from $H_O$, so every lifted subgraph remains an even cycle),
and restoring $L_1$ yields an even-cycle decomposition of $(L(G),\sigma)$,
a final contradiction.
\end{proof}

\section{A deterministic polynomial-time algorithm}\label{sec:algo}

We now show that the proof of \cref{thm:decorated} yields a deterministic
polynomial-time algorithm, establishing \cref{thm:algo}. We isolate the
two subroutines needed inside the recursion before bounding the recursion
tree.

\begin{lemma}\label{lem:algo-cycle}
Given a finite simple $3$-edge-connected cubic graph $G$ of order $n$, an
induced cycle $C$ satisfying the conclusion of \cref{lem:bridge-path} can
be computed in $O(n^3)$ time.
\end{lemma}

\begin{proof}
Start with $B = (\{x\}, \emptyset)$ for an arbitrary vertex $x \in V(G)$
and any cycle $C$ in $G - x$, found by depth-first search. Repeat the
following outer loop while $B$ is admissible:
\begin{enumerate}
  \item Compute the component $R$ of $G - V(C)$ containing $B$. While $C$
  has a chord or $G - V(C)$ has a component $K \ne R$, perform the chord
  exchange or path exchange from the proof of \cref{lem:bridge-path}.
  Each exchange strictly increases $|V(R)|$, so after at most $n$
  exchanges (each taking $O(n)$ time) $C$ is induced and $O = G - V(C)$
  is connected.
  \item Compute the bridge-block tree $T$ of $O$ in $O(n)$ time and
  locate the bridge-block $L_B$ containing $B$. If $T$ is a path, return
  $C$.
  \item Otherwise $T$ has at least $3$ leaves, so $|V(C)| \ge 6$. If
  some leaf bridge-block $L \ne L_B$ is a single vertex $\{x\}$, replace
  $C$ by the shorter $u$--$v$ arc of $C$ closed through $x$, where $u, v$
  are the two neighbours of $x$ on $C$. As verified in the proof of
  \cref{lem:bridge-path}, the new cycle $C'$ remains induced, avoids $B$,
  has connected complement, and satisfies
  $|V(C')| \le |V(C)|/2 + 2 < |V(C)|$; return to step~(ii). Because
  $|V(C)|$ strictly decreases, this inner shortening occurs at most $n$
  times per outer iteration.
  \item Once every leaf bridge-block $L \ne L_B$ satisfies $|V(L)| \ge 2$,
  choose a leaf $\ell^*$ whose pendant path $S(\ell^*)$ avoids $L_B$,
  replace $B$ by the enlarged admissible subgraph $B'$, find a new cycle
  $C$ inside the nontrivial bridgeless subgraph $\ell^*$ by depth-first
  search, and repeat the outer loop.
\end{enumerate}
Each outer iteration takes $O(n^2)$ time and strictly increases $|V(B)|$,
so the algorithm terminates after at most $n$ outer iterations in
$O(n^3)$ total time.
\end{proof}

\begin{lemma}\label{lem:algo-cdc}
Given a finite connected $3$-edge-connected loopless cubic multigraph $K$
of order $n$, a cycle double cover of $K$ can be computed in
deterministic polynomial time.
\end{lemma}

\begin{proof}
We implement the proof of Proposition~15 in Oum~\citep[Sections~4--7]{Oum26}:
\begin{enumerate}
  \item Double every edge of $K$ and delete any three of the resulting
  $3n$ edges. Call the remaining multigraph $D$. For each nonempty
  proper subset $X\subset V(K)$, let $\delta_K(X)$ be the set of edges
  with exactly one end in $X$. By $3$-edge-connectivity,
  \[
    |E(D[X])|\le 2|E(K[X])|=3|X|-|\delta_K(X)|\le 3(|X|-1).
  \]
  For $X=V(K)$ we have $|E(D)|=3(n-1)$. Summing the bound over
  the vertex sets of the components of $(V(K),F)$ gives
  $|F|\le 3r(F)$ for every $F\subseteq E(D)$, where $r$ is the rank
  function of the graphic matroid of $D$. Edmonds's matroid partition
  algorithm~\bothcite{Edm65} therefore partitions $E(D)$ into three
  forests in polynomial time. Each forest has at most $n-1$ edges and
  together they have $3(n-1)$, so all three are spanning trees.
  Projecting them to $K$ gives spanning trees $T_1,T_2,T_3$ with
  $E(T_1)\cap E(T_2)\cap E(T_3)=\emptyset$, since each original edge
  has at most two copies in $D$.
  \item For each $i \in \{1,2,3\}$, take the symmetric difference of the
  fundamental cycles of all edges in $E(K) \setminus E(T_i)$ with respect
  to $T_i$; the characteristic vectors of these three even subgraphs form
  a nowhere-zero $\F_2^3$-flow $\phi \colon E(K) \to \F_2^3$
  (\citep[Lemmas~8 and~10]{Oum26}).
  \item For each incidence $(v,e)$ take $c_{v,e}=\phi(f)$ for either
  of the other two edges $f$ at $v$. For each edge $e=uv$ set
  $d_e=c_{u,e}+c_{v,e}$. Following \citep[Propositions~14 and~15]{Oum26},
  impose $t_u+t_v+d_e\in\langle\phi(e)\rangle$. Since $\phi(e)\ne 0$,
  this amounts to two scalar equations obtained by taking dot products
  with a basis of $\phi(e)^\perp$. The resulting system has $3n$ variables (the coordinates
  of $t_v\in\F_2^3$ for $v\in V(K)$) and $2|E(K)|=3n$ equations.
  By \citep[Proposition~15]{Oum26} it is consistent, so Gaussian
  elimination finds a solution in $O(n^3)$ time.
  \item For each $s \in \F_2^3$, form the even subgraph $H_s$ of
  \citep[Lemmas~11 and~12]{Oum26}. Because $K$ is cubic, every component
  of $H_s$ with edges is a cycle, and collecting these components over
  all $s \in \F_2^3$ yields a cycle double cover $\cF$ of $K$.\qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of \cref{thm:algo}]
For a subdivision $H$ of $L(G)$ with $|E(H)|$ even, scan the supplied
replacement paths and record their lengths modulo $2$. This gives the
signing $\sigma_H \colon E(L(G)) \to \F_2$ in $O(|E(H)|)$ time.
Once an even-cycle decomposition of $(L(G),\sigma_H)$ is obtained,
replacing each edge of $L(G)$ by its subdivided path in $H$ takes
$O(|E(H)|)$ time because the cycles partition $E(L(G))$. It therefore
suffices to solve the signed marked line-graph problem on any connected
bridgeless loopless cubic multigraph $K$ of order $n = |V(K)|$ in time
polynomial in $n$, maintaining the invariant that every mark in every
recursive call consists of at most $2$ odd digons. The initial instance
has no marks. Throughout, break ties using the input order, extending
it to new vertices and edges in order of creation.

At a recursive call on a signed marked line graph over a connected
bridgeless loopless cubic multigraph $K$ of order $n$, we test for
$2$-edge cuts in $O(n^2)$ time by deleting each edge in turn and checking
for bridges.
\begin{itemize}
  \item If $K$ has a $2$-edge cut (\cref{lem:3ec}), we compute the
  maximal series class $S_0$ and the pieces $B_1,\dots,B_m$ ($m \ge 2$),
  and immediately test the total parity $s_i$ of each piece and whether
  $S_0 \cap M = \emptyset$. We then recurse \emph{once} on each piece:
  either in Case~1 (reducing each $B_i$ via \cref{lem:subcubic} to a
  subproblem of at most $|V(B_i)| - 2$ cubic vertices, or a cycle base
  case), or in Case~2 (closing each $B_i$ with a single mark of at most
  $2$ odd digons to obtain a cubic graph $K_i$ of order $|V(B_i)|$). In
  both cases each child has at most $n - 2$ cubic vertices, and the sum
  of the numbers of cubic vertices over all children is at most
  $\sum_{i=1}^m |V(B_i)| = n$.
  \item If $K$ is $3$-edge-connected and every edge is marked, we invoke
  \cref{lem:algo-cdc} and perform the lifting and spanning-tree parity
  flips of \cref{lem:all-marked} in polynomial time, with no further
  recursive calls.
  \item If $K$ is $3$-edge-connected and has an unmarked edge incident
  with an even triangle or a marked edge (\cref{lem:simple-odd}), we
  delete that edge and apply \cref{lem:subcubic}, yielding a single child
  with at most $n - 2$ cubic vertices (or a cycle base case).
  \item Otherwise $K$ is unmarked and either $K$ is the triple-edge
  multigraph (solved directly by \cref{lem:digon-cycle}) or $K$ is simple
  with all triangles odd. In the latter case we find $C$ using
  \cref{lem:algo-cycle}; if $|V(O)| = 1$ ($K \cong K_4$) we solve
  directly by \cref{lem:digon-cycle}, and otherwise \cref{sec:cap} and
  \cref{lem:subcubic} produce a single child with at most $n - 2$ cubic
  vertices (or a cycle base case).
\end{itemize}
Whenever \cref{lem:subcubic} compresses a path containing an odd digon,
the replacement mark uses at most $2$ odd digons, and the original digon
chain (of length $O(n)$) is stored for lifting on return.

Every recursive call decreases the number of cubic vertices by at least
$2$, so the depth is at most $n/2$. At each depth the cubic orders of
the active calls sum to at most $n$, by induction. A call of order $s$
produces at most $s/2$ children, counting cycle base cases as well.
Indeed, a split gives one child for each of the disjoint pieces $B_i$
of order at least $2$, and every other case gives at most one child.
Thus each subsequent level has at most $n/2$ nodes. The tree has $O(n^2)$
nodes, each performing polynomial work and recording $O(n)$ lifting data,
so the full algorithm runs in deterministic polynomial time.
\end{proof}

\Needspace{10\baselineskip}
\begingroup
\titlespacing*{\section}{0pt}{1.1\baselineskip}{0.4\baselineskip}
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{2pt}
% Keep reference text explicit for source-based bibliography extractors.

\endgroup

\end{document}